%% file: VI.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{webgreen}{RGB}{0,106,52}
\usepackage[unicode,colorlinks=true,linkcolor=red!60!black,citecolor=blue!70!black,urlcolor=webgreen]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\Om}{\Omega}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\F}{\mathbb F}
\newcommand{\dd}{\mathrm d}

\tikzset{proofbox/.style={draw,rounded corners=2pt,thin,align=center,text width=4cm,inner sep=4pt,font=\footnotesize},main/.style={proofbox,thick,fill=black!6},external/.style={proofbox,draw=blue,dashed},arr/.style={-{Stealth[length=2.2mm]},thin}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\title[Higher supercongruences and CM transfer]{Higher supercongruences and CM transfer operators}
\begin{document}
\begin{abstract}
We study the trinomial period at the CM parameter of discriminant $-8$ on a modular curve of level six. We give a transfer argument for two block supercongruences modulo $p^{2r}$, including the inert primes. The transfer on the symmetric part of a six-line double plane is the direct sum of the symmetric square of elliptic Verschiebung and two normal directions. An integral infinitesimal Torelli calculation detects the error left by this finite-dimensional quotient. The extra divisibility at inert primes uses two successive digits. We also obtain recurrences for arbitrary polynomial moments. The input period identities and normal derivative calculation are specified separately from the higher congruence argument.
\end{abstract}
\maketitle\enlargethispage{2pt}
\tableofcontents
\section{Introduction}
For $T_n(b,c)=[z^n](z^2+bz+c)^n$ put
\[
 A_n=\frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n},\qquad
 W_n=(140n+39)A_n.
\]
This is the parameter called N16 in Men\dj{}u\v{s}i\'c's work on the series $\sum_{n\ge0}W_n=5750\sqrt3/(63\pi)$. The point of departure is the level-six family of \cite{SL}, with the real evaluation treated in \cite{Real}. The complex evaluation involves a change of integration cycle. The congruences below concern finite sums, so only a germ of the period at the cusp is required.

For primes $p\ge11$ write $\epsilon=(-2/p)$ and $\chi=(-3/p)$ for the two Legendre symbols. When $\epsilon=1$, factor
\[
 p=\pi\bar\pi,\qquad \pi=a+b\sqrt{-2},\qquad v_p(\pi)=1
\]
in an embedding into $\Q_p$, and put $c_p=4a^2-2p$. This is independent of the choices since $\Z[\sqrt{-2}]$ is norm Euclidean. When $\epsilon=-1$, put $c_p=0$. For $r,k\ge0$ let
\[
 S_r(k)=\sum_{kp^r\le n<(k+1)p^r} A_n,\qquad
 V_r(k)=\sum_{kp^r\le n<(k+1)p^r} W_n .
\]
In particular $S_0(k)=A_k$ and $V_0(k)=W_k$.

\subsection*{Main results}
\begin{introtheorem}[The first moment]\label{A}
For every prime $p\ge11$, height $r\ge1$ and offset $k\ge0$,
\[
 V_r(k)\equiv p\chi V_{r-1}(k)\pmod{p^{2r}} .
\]
\end{introtheorem}

\begin{introtheorem}[The period]\label{B}
For every prime $p\ge11$ and offset $k\ge0$,
\begin{align*}
 S_r(k)&\equiv\bar\pi^2 S_{r-1}(k)\pmod{p^{2r}}
                         &&(\epsilon=1,\ r\ge1),\\
 S_1(k)&\equiv0\pmod{p^2} &&(\epsilon=-1),\\
 S_r(k)&\equiv p^2 S_{r-2}(k)\pmod{p^{2r}}
                         &&(\epsilon=-1,\ r\ge2).
\end{align*}
In particular, in both cases and for $r\ge2$,
\begin{equation}\label{e:three}
 S_r(k)-c_p S_{r-1}(k)+\epsilon p^2 S_{r-2}(k)\equiv0\pmod{p^{2r}}.
\end{equation}
\end{introtheorem}

For other moments we first give a recurrence that uses pairs of
digits. Theorem~\ref{t:short} below shortens it at split primes
and treats indices inside each trinomial. For $g\in\Z_p\langle n\rangle$ let $U_r(g,k)$ be the same block sum with summand $g(n)A_n$. Here restricted power series have coefficients tending $p$-adically to zero. Let $\mathsf T U_r=U_{r+1}$ denote the forward shift.
\begin{introcorollary}[Unrestricted degree]\label{C}
For every such $g$, prime $p\ge11$, $k\ge0$ and $h\ge0$,
\[
 P_p(\mathsf T^2) U_h(g,k)\equiv0\pmod{p^{2h+2}},
 \quad
 P_p(z)=
 \begin{cases}
 (z-\bar\pi^4)(z-p^2)(z-\pi^4),&\epsilon=1,\\
 z-p^2,&\epsilon=-1.
 \end{cases}
\]
\end{introcorollary}

Theorems~\ref{A} and \ref{B} and Corollary~\ref{C} are proved in Section~\ref{s:blocks}. The height-one case of the theorems also follows from the modular trace argument of \cite[Theorems 3.1 and 4.1]{V}. Beukers \cite{Beukers} develops the method of comparing a truncation with a modular quotient. Here the derivative in the moment is transverse to the modular curve, and the ordinary branch of a correspondence does not extend through a supersingular crossing as a section. We replace scalar quotients by maps of modules with connection. This allows us to use the same map at a split or inert prime.

\section{Proof strategy and dependencies}
The digit operator acts on an infinite-dimensional space. We first construct a quotient with five coordinates on the symmetric locus. The torus period alone would determine just one coordinate. Four further coordinates are needed for derivatives, including the quadratic period. The quotient has an integral detection property even when the period truncation vanishes modulo $p$.

\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.56cm]
\node[external] (a) at (-1,0) {Binomial transfer\\ \cite[\S\S4--5]{IV}};
\node[external] (b) at (0,0) {Double plane and periods\\ \cite[\S\S4,7]{II}};
\node[external] (c) at (1,0) {Normal and modular data\\ \cite[Prop.~2.1, \S3]{V}};
\node[proofbox] (d) at (-1,-1) {Quadratic period\\ Lemma~\ref{l:period}};
\node[proofbox] (e) at (0,-1) {Integral detection\\ Lemma~\ref{l:aff}};
\node[proofbox] (f) at (1,-1) {Five coordinates\\ Lemma~\ref{l:frame}};
\node[external] (g) at (-1,-2) {Crystalline comparison\\ \cite{BO,KM}};
\node[proofbox] (j) at (0,-2) {Comparison of transfers\\ Proposition~\ref{p:compare}};
\node[proofbox] (k) at (1,-2) {CM calculation\\ Lemma~\ref{l:cm}};
\node[proofbox] (l) at (0,-3) {Kernel contraction\\ Lemma~\ref{l:contract}};
\node[main] (n) at (0,-4) {Theorems~\ref{A}, \ref{B}\\ Corollary~\ref{C}};
\foreach \u/\v in {a/d,b/d,b/e,b/f,c/f,d/j,e/j,f/j,g/j,j/l,k/l,l/n,f/k}
\draw[arr] (\u)--(\v);
\end{tikzpicture}
\end{center}
Dashed boxes denote prior results, thin boxes the steps here and the shaded box the conclusions. Digit splitting also enters the last step. The comparison in the center is an equality of maps. It is proved on the ordinary branch at the cusp and then transported to an arbitrary lift via the connection. Only after that change of lift do we specialize to the supersingular point. We spell out the input from the companion papers so that this dependency can be checked separately.

\section{The six coordinates before restriction}\label{s:ambient}
We distinguish the binomial coefficients $\alpha_m$ from the rational terms $A_n$. Use
\[
 X=(t,s_1,s_2,s_3),\quad m=(n,k_1,k_2,k_3),\quad
 \alpha_m=\prod_i\binom n{k_i}^2,\quad
 f(X)=\sum_{m\ge0}\alpha_m X^m.
\]
Set $D_j=X_j\partial_{X_j}$ and introduce
\[
 u_i=\frac{s_i}{(1+s_i)^2},\qquad v=t\prod_i(1+s_i),\qquad
 f(X)=\sum_{n\ge0}v^n\prod_i T_n(1,u_i).
\]
The equality follows by taking the constant term of $(1+z)^n(1+s_i/z)^n$. In these coordinates $D_0=v\partial_v$. Take harmonic numbers $H_n$ with $H_0=0$ and put
\begin{align*}
 \beta_{0,m}&=2\alpha_m\sum_i(H_n-H_{n-k_i}),&
 \beta_{i,m}&=2\alpha_m(H_{n-k_i}-H_{k_i}),\\
 \ell_j&=\log X_j+\frac{\sum_m\beta_{j,m}X^m}{f(X)},&
 B(z)&=(2z_0+z_1+z_2+z_3)^2-\sum_{i=1}^3 z_i^2 .
\end{align*}
Set all index coefficients to zero off $0\le k_i\le n$. For formal logarithms the indicated derivatives mean $D_i\log X_j=\delta_{ij}$.

\subsection{Geometric and digit inputs}
Take three pairs of lines in the projective plane,
\begin{equation}\label{e:lines}
 Z_i-d_i(1\pm2\sqrt{u_i})Z_{i+1}=0,\qquad
 d_1d_2d_3=v,\qquad Z_4=Z_1 .
\end{equation}
Rescaling the plane coordinates redistributes the $d_i$. We use the open set where the six lines are distinct and no three meet, with the parameters and changes of variables invertible. The resolved double cover branched along the lines is a K3 surface. On the torus its two-form $\Om$ is the logarithmic area form in $Z_1/Z_3,Z_2/Z_3$ divided by
\[
 \prod_i\big[(1-d_i Z_{i+1}/Z_i)^2-4u_i(d_i Z_{i+1}/Z_i)^2\big]^{1/2}.
\]
Its normalized torus period is $f$. By the six-line period calculation in \cite[\S7]{II}, on a suitable basis of horizontal functionals the column of periods of $\Om$ is
\begin{equation}\label{e:period}
 \mathfrak p=f(1,\ell_0,\ell_1,\ell_2,\ell_3,B(\ell))^t .
\end{equation}
Constant complex changes of period coordinates, including translation of the logarithms, are understood. The underlying six-line differential system is studied by Hosono, Lian, Takagi and Yau \cite{HLTY}. We use the identification in the original binomial variables from \cite[Proposition 7.3 and Lemma 7.7]{II}.

For a pair $X,Y$ with $\Delta=X^p/Y$ in $1+pR$ componentwise, where $R$ is a complete separated $p$-torsion-free coefficient ring, take the transfer
\begin{equation}\label{e:transfer}
 (\LL_{X,Y}\lambda)(m)=\Delta^m
 \sum_{0\le a_i<p}X^a W_a(m)\lambda(pm+a)
\end{equation}
on $R\langle m\rangle$. Here $W_a$ is the restricted interpolation of $\alpha_{pm+a}/\alpha_m$ of \cite[Lemma 3.1]{IV}. On the support this quotient specifies it uniquely by density in $\Z_p^4$. The exponential $\Delta^m$ uses the $p$-adic logarithm. Two facts from \cite[Lemma 4.1]{IV} will be used repeatedly. Every output is affine modulo $p^2$, and a block with top indices $kp^r\le n<(k+1)p^r$ and insertion $\lambda(m)$ becomes exactly the block at $Y$ of height $r-1$ with insertion $\LL_{X,Y}\lambda$, with unchanged $k$. Insertions do not differentiate their own coefficients.

\begin{lemma}\label{l:period}
As a formal identity, for $\log Y=p\log X-\log\Delta$ one has
\begin{equation}\label{e:periodtransfer}
 (\LL_{X,Y}\lambda)(D_Y)\mathfrak p(Y)=
 \operatorname{diag}(1,pI_4,p^2)\,\lambda(D_X)\mathfrak p(X).
\end{equation}
Here $Y_i=X_i^p/\Delta_i$, and the identity applies at the cusp before any specialization at a unit value of $t$.
\end{lemma}
\begin{proof}
We verify the last coordinate in the application of \cite[Proposition 5.1]{IV}. Put $L=\log X$, let $B(z,w)$ denote the bilinear polarization of $B$, and set
\[
 c_m=\frac{B(\beta_m)}{\alpha_m}
      -24\alpha_m\sum_{j=1}^n j^{-2}
\]
on the support. We claim
\begin{equation}\label{e:quadratic}
 f B(\ell)=\sum_m X^m\big(\alpha_m B(L)+2B(L,\beta_m)+c_m\big).
\end{equation}
The left side satisfies the period equations
\begin{equation}\label{e:pde}
 D_i^2-s_i(D_0-D_i)^2,\qquad
 \prod_{i=1}^3(D_0-2D_i)-t\prod_{i=1}^3(1-s_i)(D_0+1)^3 ,
\end{equation}
where we list annihilating operators. These follow from the two trinomial equations in \cite[\S7]{II} by
$u_i\partial_{u_i}=((1+s_i)D_i-s_iD_0)/(1-s_i)$.

For the right side replace $m$ by $m+\delta$ in $\alpha_m X^m$, using gamma quotients and summing over all nonnegative indices. Apply $B(\partial_\delta)$ at zero. Since $B(e_i)=B(e_0-e_i)=0$, reciprocal gamma zeros beyond the support contribute zero. The logarithmic second derivative of the numerator contributes
$24\big((\log\Gamma)''(1)-\sum_{j=1}^n j^{-2}\big)$. Subtract $24(\log\Gamma)''(1) f$. This gives exactly the right side. The interior recurrences in \eqref{e:pde} at shifted arguments follow from the gamma recursion, in particular
\[
 (n-2k)\binom nk^2=n\left[\binom{n-1}k^2-\binom{n-1}{k-1}^2\right].
\]
At $k_i=0$ the first residual and the omitted term in the second recurrence have a factor $\delta_i^2$. At $n=0$ the second residual vanishes to order at least three, since each of the three factors gives either $\delta_0-2\delta_i$ or a reciprocal gamma zero squared. The contraction kills all these errors. The logarithmic terms on the two sides of \eqref{e:quadratic} agree. An ordinary power series solution of \eqref{e:pde} is fixed by its constant term, first at $s=0$ by the second recurrence and then in each $s_i$ by the first. The difference has zero constant term. This proves the claim. Equation \eqref{e:periodtransfer} is now precisely the quadratic transport formula of \cite{IV}.
\end{proof}
\subsection{An integral test for affine insertions}
Work over the open configuration space of \eqref{e:lines} over $\Z_p$ for $p\ge11$, adjoining the square roots by an \'etale extension. We require $v,u_i,1-4u_i$ to be units. Blow up the fifteen sections of intersection and take the double cover branched along the disjoint strict transforms. The branch class is twice the anticanonical class on the blowup. This gives a smooth proper K3 family. Let $\mathcal H$ be the orthogonal complement in its second relative de Rham cohomology of the pullback of the cohomology of the blowup. The latter is generated by the line and fifteen exceptional classes with pairing twice $\operatorname{diag}(1,-1,\ldots,-1)$, hence is an integral direct summand. We use the standard K3 Hodge numbers and degeneration of the Hodge--de Rham sequence \cite{Liedtke}. Thus $\mathcal H$ has rank six, the Hodge pieces have ranks $1,4,1$, and formation commutes with base change. The Gauss--Manin connection $\nabla$ preserves $\mathcal H$ since the divisor classes are horizontal. The form $\Om$ generates the top Hodge line integrally. In affine coordinates it is the plane area form divided by the square root of the branch equation. Blowing up a node introduces one exceptional factor both in the area form and its denominator, so the expression remains a generator along the exceptional locus.

At a point $X$ over a $p$-adically complete ring in this open set define
\begin{equation}\label{e:evaluate}
 I_X(\lambda)=\sum_\nu \lambda_\nu
      \left.(\nabla_{D_0}^{\nu_0}\cdots\nabla_{D_3}^{\nu_3}\Om)\right|_X,
 \qquad \lambda=\sum_\nu\lambda_\nu m^\nu .
\end{equation}
The derivatives commute, each iterated derivative is integral and convergence follows from restrictedness. The coefficients are inserted only after differentiating. All four derivatives are taken before restricting to a curve.

\begin{lemma}\label{l:aff}
The five sections $\Om,\nabla_{D_j}\Om$ for $0\le j\le3$ are independent modulo $p$ at each geometric point of this open set. Over an unramified discrete valuation ring an insertion with zero image under $I_X$ which is affine modulo $p^2$ is therefore divisible by $p^2$.
\end{lemma}
\begin{proof}
We give the infinitesimal argument since characteristic-zero independence would be insufficient here. The Kodaira--Spencer map of the four parameters is injective in the special fibre. Indeed, consider a deformation over the dual numbers with zero underlying deformation class. Choose a trivialization reducing to the identity. The pullback of $\mathcal O_{\mathbb P^2}(1)$ is then constant as well, by $H^1(\mathcal O)=0$. Its full linear system is the map to the plane. To see completeness, the pushforward of the structure sheaf under the double cover of the blowup $B_0$ is $\mathcal O_{B_0}\oplus K_{B_0}$. After tensoring by the line class $H$ the second summand has no sections, since $(K_{B_0}+H)\cdot H=-2$. This holds over the dual numbers too, by reduction and the exact sequence for multiplication by the square-zero ideal. Thus the three coordinate sections give the whole system, up to a projectivity.

Away from the fifteen points the map recovers its branch divisor by the discriminant of the finite double cover. Consequently the six lines are constant up to this projectivity. More explicitly, the variation of their product modulo each linear equation vanishes on the open part of that line, forcing the corresponding variation of the equation to be a scalar multiple. Distinctness preserves the labeling infinitesimally. The three pairwise centers of the designated pairs in \eqref{e:lines} are the three coordinate vertices. Fixing them leaves only diagonal projectivities. The ratio of slopes in each pair determines $u_i$ and the product of the three mean slopes determines $v$. These formulas work over the dual numbers because the means, their differences and $2$ are units. Finally $s_i\mapsto u_i$ is \'etale on this chart and $v/t$ is a unit. Thus the original tangent vector is zero.

The Hodge image of $\nabla_D\Om$ in $H^1(\Omega^1)$ is contraction of the Kodaira--Spencer class with $\Om$. This is an isomorphism on the ambient deformation space because $\Om$ is nowhere zero. The four logarithmic tangent vectors form a basis, proving independence with $\Om$. To obtain the final assertion apply independence first modulo $p$ and then after division of the affine coefficients by $p$.
\end{proof}

\section{The modular restriction and the five coordinates}\label{s:curve}
Put $B_0(x)=(3-x)(9+x)$, and restrict to
\begin{equation}\label{e:line}
 u_1=(1-x)^{-2},\qquad u_2=u_3=9/B_0(x),\qquad
 v=\frac{x(1-x)B_0(x)}{(x+3)^4}.
\end{equation}
Choose $s_i$ on the branch with $s_2=s_3$. At $x_*=9/7$ this gives
\[
 (u_1,u_2,u_3,v)=(49/4,49/96,49/96,-12/625).
\]
The $n$th sum over the lower indices is then $A_n$ by homogeneity. All parameters are units at $p\ge11$ and $1-4u_i$ are units. A triple point involving one line from each pair requires one factor in the product below to vanish. Direct multiplication gives
\[
 \prod_{\pm,\pm,\pm}
 \left(1-v\prod_{i=1}^3(1\pm2\sqrt{u_i})\right)
 =\frac{2^6\,3^2\,7^8}{5^{14}}.
\]
A triple involving both members of a pair is excluded since all slopes are finite and nonzero. This verifies the good configuration hypotheses at every prime in the statements.

\subsection{The modular data}
Here and below $q=\exp(2\pi i\tau)$ in analytic formulas and $\eta_j=\eta(j\tau)$ is the Dedekind eta function. We record the input of \cite[Theorem 7.4]{II} and \cite[Proposition 2.1 and \S3]{V}, using $\kappa,\rho$ for two auxiliary modular functions to avoid confusion with the block labels. On the cusp branch, $\zeta=\exp(\pi i/3)$ and
\begin{equation}\label{e:mirrors}
 (e^{\ell_0},e^{\ell_1},e^{\ell_2},e^{\ell_3})
  =(\zeta^2 q^{1/2},\zeta^{-2},\zeta^{-1},\zeta^{-1}).
\end{equation}
Define $w=(\eta_2/\eta_1)^{24}$, $\kappa=\sqrt w$ with leading term $q^{1/2}$,
$\rho=\eta_2\eta_6^5/(\eta_1^5\eta_3)$, $E=q\,\dd\log w/\dd q$ and $\partial=w\,\dd/\dd w$. The required rational formulas are
\begin{align*}
 B_1&=72\rho^2+16\rho+1,& C_1&=216\rho^2+36\rho+1,\\
 w&=\rho(1+9\rho)^3/(1+8\rho),&
 T&=\rho(1+8\rho)(1+9\rho)/B_1^2,\\
 V&=\frac{\kappa(1+8\rho)(1+6\rho)(1+12\rho)}
 {(1+9\rho)B_1^2},&
 x&=\frac{9T}{V-3T},\\
 M&=\frac{(x+3)^2\kappa(1+8\rho)}{x(1+9\rho)C_1},&
 F&=f|_{\eqref{e:line}}=M E .
\end{align*}
At the points
\[
 P_\pm:\quad w=1/64,\quad\kappa=1/8,\quad \rho=(-2\pm\sqrt6)/36
\]
one has, by direct substitution and differentiation,
\begin{equation}\label{e:jets}
 x=x_*,\quad M=25/21,\quad
 \delta:=\partial\log x=\pm4\sqrt6/21,\quad
 \lambda_*:=\frac{\partial\log M}{\delta}=3/80.
\end{equation}
Both $w$ and $x$ are \'etale coordinates there. The roots stay simple modulo $p\ge11$ as can be seen from the factorization of $64w-1$ with numerator $B_1(648\rho^2+72\rho-1)$.

Write $\theta=x\partial_x$, $L=v\partial_v$ and $U=u_1\partial_{u_1}$. The latter two are ambient operators. Define $C=27(x+3)(5x-3)(13x+9)$,
\begin{align*}
 a_L&=-x^2(5x^3-3x^2+531x+891)/C,\\
 b_L&=(x-3)(x+9)(5x^2+36x+27)(x+3)/C,\\
 a_U&=x(55x^3+87x^2-2295x+729)/(2C),\\
 b_U&=-(x+9)(55x^2+81)(x+3)/(2C),\\
 N_i&=i-b_i\theta \qquad(i=L,U).
\end{align*}
For $d^2=(3-x)/(3(x+1))$ with $d(0)=1$ set
\[
 P(x)=\frac{(x+3)^2}{9(13x+9)}
 \begin{pmatrix}
 -8x(2x+3)/(5x-3)&2xd\\
 (9-29x)/(5x-3)&(11x-9)d/(3-x)
 \end{pmatrix}.
\]
Use $\ell_{\rm t}=2\ell_0+\ell_1+\ell_2+\ell_3$,
$\ell_+=\ell_1+(\ell_2+\ell_3)/2$ and
$\ell_-=\ell_1-\ell_2-\ell_3$. In the symmetric tangent space the normal identities are
\begin{equation}\label{e:normal}
 N_i f=a_i F,\qquad N_i\ell_{\rm t}=0,\qquad
 F(N_i\ell_j)_{i=L,U;\,j=+,-}=\sqrt{-3}\,P(x).
\end{equation}
The sign of the square root is $i\sqrt3$ on the initial complex sheet. At $x_*$ we shall use
\begin{equation}\label{e:normalcm}\begin{gathered}
 d^2=1/4,\quad \det P=\mp125/1372,\\
 a_L=-627/2450,\quad b_L=-148/245,\quad a_L+b_L\lambda_*=-39/140,\end{gathered}
\end{equation}
where the upper sign corresponds to $d=1/2$.

\subsection{An elliptic comparison over the curve}
For the normalized level-two parameter use
\[
 \mathcal E_w:\quad y^2=z^3+z^2+\frac{z}{4+256w}.
\]
The marked point $(0,0)$ has order two. Its invariant is $j=(1+256w)^3/w$. This is the level-two uniformization with the marked subgroup $\mu_2$ at the cusp $w=0$. For example, the displayed invariant follows by substitution in the Weierstrass invariants. The same formula for the eta quotient follows by comparing the poles at the two cusps and the Fourier expansion. The branch at $w=0$ is unramified over the cusp of the $j$-line and the marked point remains nonsingular in the nodal fibre there. This identifies the marked branch. Quadratic twists of this model give the same symmetric square. Our points have $j=8000$, distinct from $0,1728$ modulo $p\ge11$.

Let $\mathcal D=H^1_{\dR}(\mathcal E_w)$ with its alternating pairing. Define the Kodaira--Spencer isomorphism on the square of the Hodge line by $\omega^2\mapsto\langle\omega,\nabla\omega\rangle$. We use
\[
 o=\operatorname{KS}^{-1}(\dd\log w)\in\Sym^2\mathcal D .
\]
Away from the cusps and ramification, $o,\nabla_\partial o,\nabla_\partial^2 o$ are an integral frame. Indeed in the Hodge graded pieces their leading entries are units times $1,2,2$ in a basis adapted to a unit Kodaira--Spencer map. In complex period coordinates $o$ has column a constant multiple of $E(1,\log q,(\log q)^2)^t$ after a constant change of basis. To see this, a relative differential with periods $1,\tau$ has Kodaira--Spencer form a nonzero constant times $\dd\tau$. Taking its square and multiplying by $\dd\log w/\dd\tau$ gives the assertion.

In $\mathcal H$ along the curve define
\begin{equation}\label{e:frame}
 e=\Om/M,\qquad e_j=\nabla_\partial^j e\quad(j=1,2),\qquad
 \binom{\nu_+}{\nu_-}=P(x)^{-1}\binom{(\nabla_{N_L}-a_L)\Om}{(\nabla_{N_U}-a_U)\Om}.
\end{equation}
We use $\mathcal H^+$ for the subspace generated in characteristic zero by these five sections.

\begin{lemma}\label{l:frame}
On the indicated regular locus the assignment
\[
 \Psi:\Sym^2\mathcal D\oplus\mathcal O^2\longrightarrow\mathcal H,\qquad
 \nabla_\partial^j o\mapsto\nabla_\partial^j e\ (0\le j\le2),\qquad
 \mathbf e_\pm\mapsto\nu_\pm
\]
is horizontal and is an isomorphism onto $\mathcal H^+$ in characteristic zero. The normal summand has the trivial connection. Every derivative insertion invariant under $m_2\leftrightarrow m_3$ takes values in $\mathcal H^+$ after inverting $p$ at the indicated CM points.
\end{lemma}
\begin{proof}
Center the logarithms in \eqref{e:period} by subtracting the constant parts from \eqref{e:mirrors}. Use the translated quadratic coordinate, a constant linear combination of all six entries. In the resulting coordinates the tangential logarithm is $\log q$, the two centered normal coordinates are zero and the antisymmetric coordinate $\ell_2-\ell_3$ is zero. The period vector of $e$ consists on the three moving coordinates of $E(1,\log q,(\log q)^2)$ and is zero on the others. Its first two derivatives, together with $e$, have nonzero Wronskian since $\partial\log q=1/E$. The comparison with $o$ therefore intertwines the connections on this summand. For the normal sections the three moving entries vanish by \eqref{e:normal}, including the quadratic derivative since the centered normal logarithms vanish. Their two normal entries form the constant matrix $\sqrt{-3}I_2$. This proves independence and horizontality. The calculations of connections are identities of algebraic functions, hence hold on the whole regular locus. Independence there also follows by constancy of rank of a horizontal map in characteristic zero.

Under $s_2\leftrightarrow s_3$ the antisymmetric period is odd and the other five are even. A symmetric derivative on the fixed locus has zero antisymmetric entry. Thus polynomial insertions have their image in the stated subspace by the period comparison. At a fixed local field point the subspace is closed, giving the claim for restricted insertions.
\end{proof}
\section{Comparison of the two transfers}\label{s:compare}
We use the relative crystalline comparison for elliptic curves, in its usual integral form \cite[Chapters 6--8]{BO}. We state explicitly the functoriality needed here. If two elliptic curves are lifted over a $p$-adically complete smooth base and their special fibres are related by a morphism, pullback on the relative crystalline first cohomology, evaluated on the base, is a horizontal map on the de Rham bundles of the lifts. This uses the evaluation of the proper smooth cohomology crystal on a smooth lift. For elliptic curves its first cohomology is locally free and commutes with base change, as also follows from the Hodge sequence. When the morphism lifts, this map is ordinary de Rham pullback. A change of lift by an element of $p$ times the base ring changes the evaluation by the Taylor isomorphism for the connection. These statements may equally be applied modulo $p^j$ on the divided power thickenings defined by $p$, then passed to the limit. We will only need the elliptic crystal. No crystalline identification of the double plane with an elliptic product is assumed.

Let $X$ be the binomial tuple at a point of the curve, $Z$ that at a lift of its relative Frobenius image. Denote by
\[
 \mathcal V_{X,Z}:\mathcal D_X\longrightarrow\mathcal D_Z
\]
the crystalline pullback by Verschiebung $\mathcal E_X^{(p)}\to\mathcal E_X$ on the special fibre. The direction of this arrow is essential. It is the pullback by the dual of the relative Frobenius. At fixed points over an unramified extension, the map is linear between the two indicated fibres, with the scalar Frobenius accounted for by the change of point. Set
\begin{equation}\label{e:Phi}
 \Phi_{X,Z}=\Psi_Z
    \big(\Sym^2\mathcal V_{X,Z}\oplus p\chi I_2\big)\Psi_X^{-1}
       \quad\text{on }\mathcal H_X^+.
\end{equation}
In this formula an inverse of $\Psi$ is required only in characteristic zero.

\begin{proposition}\label{p:compare}
Choose the sheet at the cusp specified by \eqref{e:mirrors} and \eqref{e:normal}, and continue on the same component to a point above $P_+$ as described below. Let $\sigma$ be unramified Frobenius on its local coefficient field. For this point and its conjugates, writing $Z=\sigma X$, one has, for all symmetric restricted insertions,
\begin{equation}\label{e:comparison}
 I_Z(\LL_{X,Z}\lambda)=\Phi_{X,Z} I_X(\lambda).
\end{equation}
In particular, this identity holds at supersingular primes.
\end{proposition}
\begin{proof}
We separate the comparison into three steps.

\smallskip\noindent
\emph{1. The canonical branch at the cusp.}
Put $z=q^{1/2}$. The cusp parameters are integral over an unramified extension, with $x=9z+O(z^2)$. On the target take $z^p$ and Frobenius on the constants, and call the tuple $Y$. By \eqref{e:mirrors} it is the excellent lift of \cite[Theorem A]{IV}, since $e^{\ell_j(Y)}=e^{p\ell_j(X)}$ for all four coordinates. Thus $X^p/Y$ belongs to $1+pR$ in the ring of integral cusp series. Use the formal logarithm convention of Lemma~\ref{l:period}. Choose the translations of the target logarithms as $p$ times the translations of the source. The translated logarithms on the curve have only the tangential variable $\log q$ and the target has $p\log q$. Translation preserves the identity \eqref{e:periodtransfer} with these choices, by expansion of the quadratic form. In particular the calculation involves no $p$-adic value of a complex logarithm.

For clarity on convergence, first take $\lambda$ polynomial. In a fixed coefficient of $z$, evaluation of the right and left period expressions is legitimate, since $t$ has positive order and $\log q$ is formal. The same calculation gives the period coordinates of the de Rham evaluation of the restricted output of \eqref{e:transfer}. Here is one way to see the compatibility. Use the six sections
\[
 \Om,\quad\nabla_{D_i}\Om\ (0\le i\le3),\quad \nabla_{D_0}^2\Om.
\]
After removal of the logarithms from the period columns by the triangular translation in \eqref{e:period}, their matrix has determinant with constant term $2B(e_0)=8$ at $t=0$. Indeed the derivatives of every holomorphic correction have positive $t$-order and the four linear logarithms give the identity matrix. The translation is performed after differentiation. Every higher derivative has an expansion with no negative $t$-powers in this frame, by matrix inversion. At a fixed degree its denominators are bounded independently of the order of the derivative, since derivatives multiply the series coefficients by integral powers of the indices and differentiate a polynomial of degree at most two in the logarithms. The frame expressions for a polynomial insertion agree with algebraic de Rham differentiation. The restricted limit therefore agrees coefficient by coefficient with \eqref{e:periodtransfer}. Equivalently one may multiply by the determinant of the frame before taking the limit. In an integral algebraic frame the limit exists $p$-adically by \eqref{e:evaluate}; extraction of a fixed Laurent coefficient is continuous in the $p$-adically completed Laurent ring. This justifies the use of period coordinates for the transfer of polynomial inputs even though individual harmonic series need not have bounded denominators in all degrees.

The diagonal map of \eqref{e:periodtransfer} in centered period coordinates is horizontal from the source to the pulled-back target, since period functionals are horizontal. On the moving summand it takes $e$ to
\[
 \frac{E(q)}{E(q^p)}\,e(Y)
      =R_C e(Y),\qquad R_C=p\,\frac{\dd\log w}{\dd\log w_C},
       \qquad w_C=w(q^p).
\]
This is the symmetric square of pullback by the dual of the canonical cyclic isogeny. Indeed the isogeny at the Tate cusp is induced by $z_0\mapsto z_0^p$ on the multiplicative uniformizing variable, with target nome $q^p$ \cite{KM}. Its reduction on the ordinary branch is relative Frobenius. For the dual, pullback multiplies the alternating pairing by $p$. Therefore the image of $o$ has Kodaira--Spencer form $p\,\dd\log w$, which identifies it with $R_C o(Y)$. Both maps are horizontal and agree on the cyclic vector $o$, hence agree on its first and second derivatives. If necessary one makes a quadratic extension to identify the chosen Weierstrass curve with the Tate model. The two signs of this identification induce the same symmetric square, so the equality descends.

On the other two entries the source normal matrix is $\sqrt{-3}I_2$ in the $\nu$ frame. The target normal matrix is $\sigma(\sqrt{-3})I_2=\chi\sqrt{-3}I_2$ by the conjugate version of \eqref{e:normal}. Multiplication of the logarithmic entries by $p$ gives $p\chi I_2$ between the frames. This proves \eqref{e:comparison} at the cusp for $Y$ in place of $Z$. In particular the coefficient $p\chi$ uses the conjugate chart, even though the modular functions $x$ and $F$ have rational expansions.

\smallskip\noindent
\emph{2. Change of target.}
Work for the moment in the $p$-adic completion of $W((z))$, where $W$ is an unramified coefficient ring containing the constants of the charts. Let $Z$ be another target on the curve with the same reduction as $Y$. All the entries in these tuples are units here. Directly from \eqref{e:transfer},
\[
 \LL_{X,Z}\lambda=(Y/Z)^m\LL_{X,Y}\lambda .
\]
For a section $s$ and logarithmic coordinates $D_i$ the Taylor transport from $Y$ to $Z$ sends $s(Y)$ to
\begin{equation}\label{e:taylor}
 \sum_{\nu\ge0}\frac{\log(Y/Z)^\nu}{\nu!}
            (\nabla_D^\nu s)(Z).
\end{equation}
To verify the direction, on a scalar function the expansion about $Z$ gives its value at $Y$. The same formula for a connection follows by the formal Taylor expansion in flat coordinates, or by the Leibniz rule in the divided power neighborhood of the diagonal. It converges integrally since the logarithms lie in $p$ times the ring. Applying \eqref{e:taylor} to each differentiated section in \eqref{e:evaluate}, with the insertion coefficients frozen, gives
\[
 I_Z(\LL_{X,Z}\lambda)
      =\operatorname{Taylor}_{Z\leftarrow Y} I_Y(\LL_{X,Y}\lambda).
\]
Although written in ambient coordinates, this transport along the two curve points is exactly transport for the restricted connection. Indeed the Taylor isomorphism of an integrable connection pulls back to the Taylor isomorphism of the induced connection, by the chain rule on each infinitesimal diagonal. Lemma~\ref{l:frame} thus identifies it with transport for the symmetric square and the constant normal connection. All sections in the formula for $\Psi$ are integral on the regular locus, so the identification with transport can be made in the forward direction before inverting a minor. By the change-of-lift property of the elliptic crystal, the composite on the moving part is $\Sym^2\mathcal V_{X,Z}$. This proves the desired formula for the new target in the completed Laurent ring.

\smallskip\noindent
\emph{3. Specialization.}
Here are details ensuring that the comparison extends to the required supersingular fibre. Work over $W$, enlarged if necessary. The smooth model of $\kappa^2=\rho(1+9\rho)^3/(1+8\rho)$ has geometrically irreducible special fibre, since the four distinct points of odd order remain distinct for $p\ge11$. Remove the cusps and the zeros or poles where the displayed parameters, $M,\delta,\det P$, the elliptic Kodaira--Spencer map or the configuration hypotheses fail. Use the open where $x$ is an \'etale coordinate. These removals preserve $P_\pm$ by \eqref{e:jets}, \eqref{e:normalcm} and the configuration calculation. The additional choices of $s_1,s_2=s_3,d$ and, if used, $\sqrt{u_i}$ are finite \'etale on this open. Work on the component of the geometric special fibre selected by the cusp expansion, lifting its idempotent in the $p$-adic completion. Every such component maps onto the connected base, since its map is finite \'etale and nonempty. It therefore contains a point above the reduction of $P_+$. Hensel lifting above the given $P_+$ fixes the desired point. The conjugate components are treated using their conjugate cusp expansions.

On a suitable affine open of this component let $A$ be the $p$-adically completed ring. It is $p$-torsion-free and separated, and the reduction is a domain. The cusp expansion embeds $A$ in the completed Laurent ring of step 2. In detail the reduction of the expansion embeds the function field of the indicated special component into a Laurent field by its nonconstant parameter $x=9z+\cdots$ and the chosen branches. Denominators of reductions nonzero in that field are units in the completed Laurent ring. Lifting the expansions and using separatedness gives the injection. Further localization near the chosen point is permitted for the same reason. Thus one can use free frames of all the bundles there.

Choose a target lift by prescribing
\[
 x_Z=x_*(x/x_*)^p
\]
and lifting the other functions by \'etaleness with reductions their $p$th powers. More precisely one uses the conjugate target chart and formal \'etaleness over the $x$-line modulo successive powers of $p$. At the chosen point this gives exactly the conjugate lift, since $x_*$ is rational and the lifted coordinates with these reductions are unique. Both sides of \eqref{e:comparison} now make sense over $A$ after clearing the inverse frame. To be explicit, choose five rows of $\Psi_X$ whose minor is nonzero in characteristic zero at the chosen point. Multiply by that minor and use the adjugate of the projected frame for $\Psi_X^{-1}$. The terms involving $\LL$ are integral by \eqref{e:evaluate}, and the elliptic crystalline pullback is defined over the whole base. The identity after multiplication holds in the completed Laurent ring by steps 1 and 2 and hence in $A$. Specialize, then divide by the nonzero minor in characteristic zero. This proves \eqref{e:comparison} for polynomial inputs. Continuity in the coefficients proves it for restricted inputs. No inverse of an ordinary Hasse invariant is used at the CM point.
\end{proof}

\section{CM and the contraction at each digit}\label{s:blocks}
Write $X_j=\sigma^j X$ at the chosen point and put $\LL_j=\LL_{X_j,X_{j+1}}$, $\Phi_j=\Phi_{X_j,X_{j+1}}$. All entries of these points lie in an unramified extension of degree at most two, since the radicands at $x_*$ are rational and the modular parameters involve only $\sqrt6$. Hence $X_{j+2}=X_j$, including the choices of normal and modular sheet. Let $\omega_j=\Om(X_j)$ and
\[
 \mathcal W_j=(140\nabla_L+39)\Om|_{X_j}= I_{X_j}(140m_0+39).
\]

\begin{lemma}[The CM action]\label{l:cm}
At the indicated points one has
\begin{align*}
 \Phi_j\mathcal W_j&=p\chi\mathcal W_{j+1},\\
 \Phi_j\omega_j&=\bar\pi^2\omega_{j+1} &&(\epsilon=1),\\
 \Phi_j\omega_j&\in p^2\mathcal H_{X_{j+1}},\qquad
       \Phi_{j+1}\Phi_j=p^2 I &&(\epsilon=-1).
\end{align*}
For either sign $P_p(\Phi_{j+1}\Phi_j)=0$ on $\mathcal H_{X_j}^+$.
\end{lemma}
\begin{proof}
We detail how the two quadratic characters arise. At $w_*=1/64$ the marked elliptic curve is the CM curve at $\tau=i/\sqrt2$. Indeed the Fricke involution sends $w$ to $1/(4096w)$ and fixes that positive point. The lattice $\langle1,\tau\rangle$ has endomorphism ring $\Z[\sqrt{-2}]$. The degree-two endomorphism $\alpha=\sqrt{-2}$ induces the Fricke isogeny at the fixed point. These statements can also be checked by the action of $2\tau$ on the lattice, which has kernel generated by $1/2$.

Let $V$ denote the pullback by Verschiebung at the special elliptic fibre over $\F_p$, evaluated on the de Rham module of the lift. It has determinant $p$. The action on the alternating pairing follows from degree, or from the duality of Frobenius and Verschiebung. The CM endomorphism is defined over $\Q(\sqrt{-2})$ because Galois acts on it through its derivative on the invariant differential, which identifies the endomorphism ring in characteristic zero. It extends over good reduction. Therefore $V$ commutes with $\alpha^*$ at split primes and anticommutes at inert primes, by naturality of relative Frobenius and duality. The eigenlines of $\alpha^*$ have eigenvalues $\pm\sqrt{-2}$. At inert primes $V$ exchanges them, so its trace is zero and $V^2=-p I$. On the symmetric square the mixed line has eigenvalue $-p$ at inert primes and $p$ at split primes, by the determinant of an antidiagonal or diagonal matrix.

At split primes the reduction of the norm-$p$ endomorphism $\pi$ is purely inseparable since its derivative on the Hodge line is zero modulo $p$. It differs from relative Frobenius only by an automorphism of the target. Such an automorphism is a sign since $j=8000$ is different from $0$ and $1728$ in the residue field. Thus $V$ is the pullback of $\pm\bar\pi$ and its square on the Hodge tensor $o$ in the sense of $\Sym^2 V$ is multiplication by $\bar\pi^2$. The other eigenvalues of $\Sym^2 V$ are $p$ and $\pi^2$. At inert primes the special Verschiebung kills invariant differentials. Indeed its map on that one-dimensional line commutes with scalars while interchanging the two distinct CM characters, and so it is zero there. The de Rham image of a generator of the Hodge line of the lift is consequently divisible by $p$. On $o$ the symmetric square is divisible by $p^2$ in the full symmetric square lattice. Its image under $\Psi$ is still divisible by $p^2$, by the integral elliptic frame and \eqref{e:frame}. This argument requires integrality only in the forward direction. Since $M$ takes the same unit value on both sheets, this proves the assertions for $\omega_j$. On the normal directions two steps act by $p^2$, proving the claims about the two-step polynomial.

To identify the first moment, the middle vector $\nabla_\partial o$ must lie on the mixed line exactly. On a neighborhood of the fixed point the Fricke map carries $\dd\log w$ to $-\dd\log w$. Pullback by the degree-two isogeny thus takes the target section $o$ to $-2o$ by Kodaira--Spencer. Differentiating this horizontal comparison and using $\partial\log(1/(4096w))=-1$ gives eigenvalue $+2$ on $\nabla_\partial o$ at the fixed point. It is precisely the mixed eigenspace of $\Sym^2\alpha^*$, since the two pure squares have eigenvalue $-2$. Consequently $\Phi_j$ takes $e_1$ to $\epsilon p$ times the next $e_1$.

By \eqref{e:normalcm} the coefficient of $\Om$ cancels in the decomposition
\[
 \mathcal W_j=
 140 P_{L,\bullet}(x_*)\binom{\nu_+}{\nu_-}_{\!j}
       +140 b_L(x_*)\,\frac{M}{\delta_j}\, e_{1,j}.
\]
Indeed $L=N_L+b_L\theta$ and $\theta\log M=\lambda_*$ at the point. The normal row is the same on conjugate sheets because $d=\pm1/2$ is rational once chosen. The tangential coefficient changes by $\delta_{j+1}/\delta_j=(6/p)$. Hence the tangential factor relative to the next coefficient is $\epsilon p(6/p)=p\chi$, exactly the normal factor in \eqref{e:Phi}. This proves the weighted identity.
\end{proof}

Let $\mathcal K_j$ be the kernel of $I_{X_j}$ on symmetric restricted insertions over the unramified coefficient ring. The symmetry is preserved by $\LL_j$, by the equal parameters and the symmetry of the digit interpolation.

\begin{lemma}\label{l:contract}
For every $j$,
\[
 \LL_j\mathcal K_j\subset p^2\mathcal K_{j+1}.
\]
More generally a symmetric insertion in the kernel which is affine modulo $p^2$ belongs to $p^2$ times the kernel.
\end{lemma}
\begin{proof}
Proposition~\ref{p:compare} puts the image in the next kernel. By \eqref{e:transfer} and the digit interpolation it is affine modulo $p^2$. Now use Lemma~\ref{l:aff} and the torsion-freeness of the de Rham module, which makes the kernel saturated.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{A} and \ref{B}]
Use the polynomial $g=140m_0+39$. By Proposition~\ref{p:compare} and Lemma~\ref{l:cm},
\[
 \LL_0 g-p\chi g\in\mathcal K_1,\qquad
 \LL_0 1-\bar\pi^2\in\mathcal K_1\quad(\epsilon=1).
\]
Both differences are affine modulo $p^2$, hence in $p^2\mathcal K_1$. Each further digit contributes two more powers by Lemma~\ref{l:contract}. Split the block $r$ times using \eqref{e:transfer} and sum over the final lower indices with $m_0=k$. The scalar terms on the target represent the same rational sequences since conjugation leaves $v,u_i$ fixed. This gives Theorem~\ref{A} and the split assertion of Theorem~\ref{B}.

For $\epsilon=-1$, the image of $\LL_0 1$ is divisible by $p^2$ in the de Rham lattice by Lemma~\ref{l:cm}. Since $\LL_0 1$ is affine modulo $p^2$, the independence in Lemma~\ref{l:aff} gives $\LL_0 1=p^2 b$ with $b$ integral. This proves the first-height assertion. The second step now satisfies
\[
 I_{X_2}(\LL_1 b-1)=0
\]
by the two-step action on $\omega_0$ and $X_2=X_0$. The expression $\LL_1 b-1$ is affine modulo $p^2$, hence belongs to $p^2\mathcal K_2$. Thus
\[
 \LL_1\LL_0 1-p^2\in p^4\mathcal K_2 .
\]
This is the extra gain needed at the inert primes. Applying the remaining $r-2$ digits proves the inert recurrence. Finally for split primes use $c_p=\pi^2+\bar\pi^2$ and write the defect in \eqref{e:three} as
\[
 (S_r-\bar\pi^2 S_{r-1})-\pi^2(S_{r-1}-\bar\pi^2 S_{r-2}).
\]
The second parenthesis has valuation at least $2r-2$, and $v_p(\pi^2)=2$. This completes Theorem~\ref{B}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C}]
Put $\mathcal R=\LL_1\LL_0$. By the two-step periodicity and Lemma~\ref{l:cm}, $P_p(\mathcal R)g(m_0)$ belongs to $\mathcal K_0$. Its nonconstant powers in $\mathcal R$ are affine modulo $p^2$ and the constant coefficient of $P_p$ is divisible by $p^2$. The expression therefore belongs to $p^2\mathcal K_0$. Apply $h$ more digits, obtaining divisibility by $p^{2h+2}$. In the final block evaluation, the term $\mathcal R^i$ has removed $2i$ digits before these last $h$ digits. Thus it represents $U_{h+2i}(g,k)$, which proves the assertion.
\end{proof}

\section{Examples and further directions}
The unweighted polynomial $1-c_pT+\epsilon p^2 T^2$ is the weight-three CM factor for the squared norm-generator character of $\Q(\sqrt{-2})$. At a split prime the reciprocal roots are $\pi^2,\bar\pi^2$. At an inert prime the prime ideal has norm $p^2$ and character value $p^2$. The weighted sum instead isolates the mixed tensor and two transverse constant directions. Formula \eqref{e:normalcm} makes the cancellation visible. Any other integral affine insertion whose de Rham image is a compatible eigenvector yields the same block argument with its eigenvalue.

For $p=11$, $r=2$, $k=0$ one has $c_p=14$ and $\chi=-1$. The values modulo $11^5$ are
\[
 (S_0,S_1,S_2)=(1,1950,129666),\qquad
 (V_1,V_2)=(5258,73931).
\]
The two defects in \eqref{e:three} and Theorem~\ref{A} are respectively $7\cdot11^4$ and $9\cdot11^4$ modulo $11^5$. The exponent in these statements cannot be increased uniformly. At $p=13$ the curve is supersingular and Theorem~\ref{B} gives $S_2(0)\equiv169\bmod13^4$ even though $S_1(0)\equiv0\bmod13^2$.

The restriction $p\ge11$ keeps all the displayed charts smooth and the normalizations integral. The proof gives no automatic extension to $p=7$, where the coordinates reduce differently. To apply the same construction to another curve one needs a quotient with horizontal coordinates, a compatible mirror lift at a cusp, and integral detection of affine insertions. A scalar modular parametrization does not by itself supply these three ingredients. At another CM point the second step might also involve a longer orbit of the parameter sheets.

\input{limits}
\input{flag}
\par\smallskip\noindent\textbf{Open question.}\enspace Can one obtain the transfer comparison by a second proof
which constructs the integral crystalline maps on the same
lattices? In particular, any extension through bad reduction
would need a replacement for the smooth comparison. Further
congruence tests alone cannot supply that map.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/VI/}. The principal entry points are \path{Code/VI/code/blocks.py}, \path{Code/VI/code/check.py}, \path{Code/VI/code/towers.py}, \path{Code/VI/moments_R6.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The additional script \texttt{moments\_R6.py} checks the two
distinct centered lower moments in Theorem~\ref{t:short} at
$p=11,13,17,19,23,29,31$. It uses the three-term recurrence
for $T_n$ and the identity $2c\partial_cT_n=n(T_n-bT_{n-1})$
from homogeneity. Applying the same identity twice gives the
second moment. The script checks the shortened recurrence for
$j_1^2$ and $j_2j_3$ at $p=11,13,17,19$, including $h=1$ at
$11$ and $13$. These are independent finite checks of the
conclusions. They do not verify the crystalline comparison.

The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{Seven Lines grid in the Supercongruences Atlas} records numerical values on the original real branches. The point N16 on the second component lies outside that grid. The local checks are separate from the numerical catalogue.

The accompanying \texttt{towers.py} works modulo $p^{2r+1}$ using integer polynomial arithmetic. For each pair $(b,c)$ it doubles the precision in the series variable by the iteration
\[
 R\longmapsto R(3-D R^2)/2,\qquad D=1-2bz+(b^2-4c)z^2 ,
\]
starting with $1$ and checking $D R^2=1$ to the final precision. This computes the generating series of $T_n(b,c)$ without division by indices divisible by $p$. The file \texttt{towers.csv} records 1029 tests of \eqref{e:three} and Theorem~\ref{A}, all passing. The ranges are given below. Each extended range replaces the usual offsets by $0\le k\le p^2$.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$r$ & primes & usual offsets & extended primes & cases\\
\midrule
2 & $11\le p\le163$ & $0\le k<4$ & $11,13,17$ &706\\
3 & $11\le p\le37$ & $0\le k<4$ & $11,13$ &316\\
4 & $11,13,17$ & $0,1$ & none &6\\
5 & $11$ & $0$ & none &1\\
\bottomrule
\end{tabular}
\end{center}
These are CPU computations with Python and python-flint 0.9.0. They provide checks independent of the geometric comparison. The proof does not use a search over primes.

The auxiliary script \texttt{check.py} also checks the stronger unit-root version in all 607 split rows by lifting the unit root of $z^2-c_p z+p^2$ by $z\mapsto c_p-p^2/z$. It verifies the two displayed examples independently using the exact recurrence
\[
 (n+1)T_{n+1}=(2n+1)bT_n+n(4c-b^2)T_{n-1}.
\]
For Corollary~\ref{C}, it checks $g=n^j$ for $0\le j\le7$ at the inert primes $13,23,29,31$, with $k=0,1$ and $h=0$, and also $h=1$ for $13$. At the split prime $11$ it checks the same eight monomials for $k=h=0$, using Newton iteration up to length $11^6$.

\section*{Provenance}
The N16 parameter and the underlying first-moment question arose from Vedran Men\dj{}u\v{s}i\'c's investigations. This manuscript develops the joint trinomial period project. OpenAI ChatGPT and Codex assisted in deriving the higher transfer, examining its proof, preparing the text and running exact tests. The comparison in Proposition~\ref{p:compare} in particular is submitted for independent author review. No formal proof assistant verification is claimed.

\end{document}

%% file: limits.tex
\subsection{Normalized limits and exact valuations}
The height estimates have consequences even when the individual
blocks tend to zero. Fix $k\ge0$. All limits below are taken in
$\Q_p$.

\begin{corollary}\label{c:limits}
The sequence $V_r(k)/(p\chi)^r$ converges. Its limit agrees with
its $r$th term modulo $p^{r+1}$. In particular,
\[
 v_p(V_r(k))=r\qquad\text{if }p\nmid W_k .
\]
At a split prime $S_r(k)/\bar\pi^{2r}$ converges with error divisible
by $p^{2r+2}$, and $S_r(k)$ is a unit whenever $A_k$ is.
At an inert prime the sequences
\[
 p^{-2j}S_{2j}(k),\qquad p^{-2j-2}S_{2j+1}(k)
\]
are integral and converge with errors divisible by $p^{2j+2}$.
In particular $v_p(S_{2j}(0))=2j$. For $k=0$ the weighted
valuation is exactly $r$ except at $p=13$, where it is at least
$r+1$ for $r\ge1$.
\end{corollary}
\begin{proof}
Divide the successive differences in Theorem~\ref{A} by $(p\chi)^r$
to get valuation at least $r$. For the split period the denominator
is a unit. For the inert period the differences from $j-1$ to $j$
after dividing have valuations at least $4j-2j$ and
$4j+2-(2j+2)$ for the two parities. Their initial terms are
$A_k$ and $S_1(k)/p^2$. The ultrametric inequality gives all the
error estimates, including at $j=0$. The assertions on valuations
follow by reduction modulo $p$, since $A_0=1$ and $W_0=39$.
\end{proof}
For example the two limits at inert primes retain the parity
information removed by restricting to a single step. An
interpretation of the limiting constants as special values
would require additional input.

%% file: flag.tex
\subsection{A shorter recurrence and the lower indices}\label{s:flag}
A common filtration of the two conjugate fibres gives a shorter
recurrence at split primes. We can also retain the indices in
the trinomial coefficients themselves. These indices differ
from the auxiliary binomial indices $k_i$.

For $g\in\Z_p\langle n,j_1,j_2,j_3\rangle$ define $A_n[g]$ by
expanding each trinomial in $A_n$ as
\[
 T_n(b,c)=\sum_{0\le 2j\le n}
       \binom n{2j}\binom{2j}j b^{n-2j}c^j
\]
and inserting $g(n,j_1,j_2,j_3)$ in the triple sum. Write $U_h(g,k)$
for the resulting block of height $h$ and offset $k$. This extends
the notation used in Corollary~\ref{C}.

\begin{theorem}\label{t:short}
For $p\ge11$, $h,k\ge0$ and every such $g$,
\[
 Q_p(\mathsf T)U_h(g,k)\equiv0\pmod {p^{2h+2}},\qquad
 Q_p(z)=
 \begin{cases}
 (z-p\chi)(z^2-c_p z+p^2),&\epsilon=1,\\
 z^2-p^2,&\epsilon=-1.
 \end{cases}
\]
For any of the three weights
$80j_1+11$, $1000j_2+141$, $1000j_3+141$ one has the stronger
one-step assertion
\[
 U_r(g,k)\equiv p\chi U_{r-1}(g,k)\pmod {p^{2r}}
 \quad (r\ge1).
\]
\end{theorem}
\begin{proof}
We first specify the insertions on each sheet. Average $g$ over
interchange of $j_2,j_3$. This preserves the sums and is integral.
For a polynomial use the operator $g(L,U_1,U_2,U_3)$ with
$U_i=u_i\partial_{u_i}$ at fixed $v$ and other $u$'s.
It acts on $f_n$ by exactly the prescribed insertion. In binomial
coordinates it uses
\[
 L=D_0,\qquad U_i=\frac{1+s_i}{1-s_i}D_i
                              -\frac{s_i}{1-s_i}D_0 .
\]
This follows by differentiating both $u_i$ and $v$.
Expand by the product rule with all coefficient functions moved
to the left before evaluation at $X_j$. In particular the
derivatives of the displayed fractions must be included for
higher powers. Replace each $D_i$ by $m_i$ after this expansion,
giving a symmetric insertion $g_j$ at sheet $j$. The denominators
are units by the good configuration conditions. Derivation
preserves the integral ring localized at the $1-s_i$.
Thus this conversion has norm at most one for the coefficient
supremum norm and extends by continuity to restricted series.
The final block values are the same on every sheet.

Identify the underlying de Rham spaces through their common
$(v,u_1,u_2,u_3)$, taking $d_1=d_2=1$ and $d_3=v$ in
\eqref{e:lines}. The equation of the double cover and the displayed
form $\Om$ use the product of the branch factors, so changing
the labels of the two lines of a pair changes neither. In this
identification $I_{X_j}(g_j)$ is a single vector independent of
$j$, namely the value of $g(\nabla_L,\nabla_{U_1},\nabla_{U_2},
\nabla_{U_3})\Om$ by the chain rule. This is an assertion about
the initial insertions. Their digit transforms need not be
sheet independent.

Over the unramified coefficient field use the filtration
\[
 0\subset F_1=\langle\Om\rangle\subset
 F_2=\langle\Om,\nabla_\theta\Om,\nu_+,\nu_-\rangle
 \subset F_3=F_2+\langle\nabla_\theta^2\Om\rangle .
\]
It is common to the two sheets. Indeed $d=\pm1/2$ is fixed by
$\sigma$, so the $\nu$ vectors are identical by \eqref{e:frame}.
The operator $\theta$ is taken in the rational $x$-family. The
chain rule and Lemma~\ref{l:frame} give $F_3=\mathcal H^+$ and
the successive dimensions $1,4,5$. More explicitly at sheet $j$,
\[
 e_1=\frac{\delta_j}{M}(\nabla_\theta-\lambda_*)\Om,\qquad
 e_2\equiv \frac{\delta_j^2}{M}\nabla_\theta^2\Om\pmod {F_2}.
\]
In the second equation derivatives of the scalar coefficients
only yield lower terms. Both $\delta_j^2$ and $M$ are independent
of the sheet.

At a split prime the maps $\Phi_j$ preserve this filtration.
Their actions on $F_1$, $F_2/F_1$, $F_3/F_2$ in the common
coordinates are respectively
\[
 \bar\pi^2,\qquad p\chi,\qquad \pi^2 .
\]
For the first two this follows from Lemma~\ref{l:cm} and
$\delta_{j+1}/\delta_j=(6/p)=\chi$ at split primes.
For the last, the square of the Hodge line and the mixed line
in the elliptic summand account for its first two eigenvalues.
The remaining quotient has eigenvalue $\pi^2$ in the elliptic
frame. The equality of the leading coefficients of $e_2$
above gives the same scalar in common coordinates.

For a polynomial $D(z)=\sum_{i=0}^d a_i z^i$, align all terms
at a common final sheet $j\ge d$ by setting
\[
 B_j(D)=\sum_{i=0}^d a_i\LL_{j-1}\cdots\LL_{j-i}g_{j-i}
\]
with the empty product interpreted as the identity. Then
\[
 B_j((z-c)D)=\LL_{j-1} B_{j-1}(D)-c B_j(D).
\]
Starting from the common initial vector, taking the first
difference with $c=\pi^2$ puts the evaluations in $F_2$.
To take the next difference one needs more than membership
in $F_2$. In particular, maps with the same action on associated
graded spaces could have different off-diagonal entries.
We verify here that the full maps at split primes agree in
common coordinates.

The vector $e_1$ changes only by the ratio of the two $\delta$'s.
It therefore gives a common eigenline. For the remaining direction
use the cup product on the moving summand
$\langle\Om,\nabla_\theta\Om,\nabla_\theta^2\Om\rangle$.
Under $\Psi$ it is a nonzero multiple of the invariant quadratic
pairing on a symmetric square. Indeed in horizontal period
coordinates the moving plane curve has projective coordinates
$(1,\log q,(\log q)^2)$ and is isotropic. The only quadratic
equation vanishing identically there is a multiple of the conic
equation. The multiple is nonzero since the derivative of the
period along the line has nonzero norm by the polar form in
\cite[Proposition 2.1, proof]{V}, with moving logarithmic coordinate
$\log q$. The identities persist at the CM points by horizontality.
Consequently the complementary pure CM square is the unique
isotropic line distinct from $F_1$ in the moving plane orthogonal
to the mixed line. In fact in an elliptic eigenbasis the two
isotropic directions in that orthogonal complement are the
two pure squares. This description is common to both sheets.
Together with the two normal lines it splits the filtration into
common eigenspaces. The scalars computed on its graded pieces
therefore determine a single map. Denote this map by $T$.
Proposition~\ref{p:compare} now gives
$I_{X_j}(B_j(Q_p))=Q_p(T)I_{X_j}(g_j)=0$.
At inert primes the same vanishing follows directly by applying
Lemma~\ref{l:cm} for two successive digits.

Every positive power in $B_j(Q_p)$ ends with a digit, so it is
affine modulo $p^2$. The constant coefficient of $Q_p$ is
divisible by $p^2$. Lemma~\ref{l:contract} gives
$B_j(Q_p)\in p^2\mathcal K_j$. Applying $h$ more digits and
evaluating at top index $k$ proves the recurrence with the
stated precision. The alignment is legitimate because each
term started from the same rational weighted sum on its own
sheet.

Finally $\nabla_L\Om$ and $\nabla_{U_1}\Om$ decompose into
the normal vectors, the mixed line and respective multiples
$-39/140,-11/80$ of $\Om$, by \eqref{e:frame} and
$a_U+b_U\lambda_*=-11/80$. On the common mixed and normal
directions the multiplier is $p\chi$ for either splitting
type, by Lemma~\ref{l:cm} with the sheet ratio. At $x_*$,
\[
 \theta=\tfrac{147}{40}L-9U_1+\tfrac58(U_2+U_3).
\]
Thus the average of the two last derivatives has coefficient
$\tfrac45(3/80+(147/40)(39/140)-9(11/80))=-141/1000$
on $\Om$. Each indicated centered weight therefore has
$\LL_j g_j-p\chi g_{j+1}$ in the next kernel. Its insertion is
affine modulo $p^2$, so contraction as in Theorem~\ref{A}
proves the last assertion.
\end{proof}